\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={Products of three integers in short intervals and Erdos problem 962},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}

\newcommand{\e}{\mathrm e}

\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}

\title{Products of three integers in short intervals\\and Erd\H{o}s problem 962}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 27, 2026}

\begin{document}

\maketitle

\begin{abstract}
I prove that, for every $\eps>0$ and all sufficiently large real $x$, the interval
$(x,x+x^{138/355+\eps}]$ contains at least $x^{3/355}$ distinct integers that are
products of three positive integers, each at most $x^{138/355+\eps}$.
It follows that $k(N)\ll_\eps N^{138/355+\eps}$ in Erd\H{o}s problem~962.
The same bound holds for the least $h$ such that one of
$N,N+1,\ldots,N+h$ divides the product of the others.
For $1\le g\le x^{19/355}$, I obtain at least $g x^{3/355}$ such integers
in $(x,x+g^2x^{138/355+\eps}]$ with the three factor residues prescribed
individually modulo $g$.
The proof uses fifth powers in the modulus of a quadratic approximation to
a reciprocal square root. They turn the slope at the point of inflection
into a quadratic phase. I use Schmidt's Subspace Theorem to choose a leading
coefficient for which the phase admits a rational approximation with
denominator in a prescribed range. A mean square over the frequencies
$hm^2$ then gives the required one-sided approximation to an integer.
\end{abstract}



\newpage
\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

For a positive integer $N$, let $k(N)$ be the largest integer $h$ for which
some $1\le r\le N$ satisfies
\[
                 P^+(r+i)>h\qquad(1\le i\le h),
\]
where $P^+(m)$ is the largest prime divisor of $m>1$ and $P^+(1)=1$.
\citet[p.~183, problem~5]{E65} asked how large $k(N)$ can be.
In the notation of \citet[p.~273, (7)]{E76}, the question concerns the
least starting point of such a block of given length. The conjectured
upper bound, in the formulation of problem~962 \citep{Bloom}, is
\[
                 \log k(N)\le(\log N)^{1/2+o(1)}.
\]
I prove a power bound for $k(N)$ by finding, in every sufficiently
long block, integers that split into three small factors.

\begin{theorem}\label{main}
Put $\theta_0=138/355$. For every $\eps>0$ and all sufficiently large real
$x$, at least $x^{3/355}$ distinct integers $m$ in
\[
                         (x,x+x^{\theta_0+\eps}]
\]
admit a factorization $m=a_1a_2a_3$ with $a_i$ positive integers and
$\max_i a_i\le x^{\theta_0+\eps}$.
\end{theorem}

Let $f(n)$ be the least positive integer $h$ such that some term of
$n,n+1,\ldots,n+h$ divides the product of the other terms. \citet[p.~90, problem~15]{E63} asked for an upper bound for $f(n)$.

\begin{corollary}\label{cor}
For every $\eps>0$,
\[
                     k(N)+f(N)\ll_\eps N^{138/355+\eps}.
\]
More precisely, put $H=N^{\theta_0+\eps}$. For all sufficiently large $N$,
at least $N^{3/355}$ distinct integers in $[N,N+H/2]$ each divide
the product of the integers in $(N+H/2,N+H]$.
\end{corollary}

\begin{proof}
Apply \cref{main} with $x=r$. If $h\ge r^{\theta_0+\eps}$, the block
contains an integer all of whose prime factors are at most $h$. Thus
$h<r^{\theta_0+\eps}$ for every sufficiently large start $r$. For bounded $r$ one has
$h<r+1$ by considering the first term.

For the other assertion take $x=N$ and replace $\eps$ by $\eps/2$ in
\cref{main}. Write $H=N^{\theta_0+\eps}$. Each resulting $m$ lies
below $N+H/2$ and has $a_1+a_2+a_3<H/2-1$ for large $N$.
Place disjoint blocks of $a_1,a_2,a_3$ consecutive integers in
$(N+H/2,N+H]$. Each contains a multiple of its length. The three
multiples are distinct, so their product is divisible by $m$ without
any coprimality assumption. The same half-interval works for every
$m$, though the blocks may depend on $m$. Finally $f(N)\le N$ handles
the bounded values of $N$.
\end{proof}

\subsection{Comparison with earlier bounds}

\citet[Theorem~2]{ES} proved $k(N)<(16N)^{2/5}$ for sufficiently large
$N$. \citet[Theorem~1.1 and Corollary~1.2]{Korsky} obtained the exponent
$7/18$ for both functions. The saving in \cref{cor}, apart from the
$\eps$ loss, is
\[
                     \frac7{18}-\frac{138}{355}=\frac1{6390}.
\]
Korsky chooses a quadratic polynomial that permutes the residue classes
modulo a power of two. I use odd moduli of the form $wa^5$ instead.
The fifth power makes the slope in \eqref{slope} quadratic in $a$.
To obtain a root modulo $wa^5$, I vary the constant term of the
polynomial rather than require it to induce a permutation.
The use of Schmidt's Subspace Theorem in \cref{escape} makes the
threshold for $x$ ineffective.

\subsection{Prescribing the factors modulo an integer}

Allowing a longer interval gives more products and permits congruence
conditions on the individual factors.

\begin{theorem}\label{general}
Fix $\theta_0\le\theta<7/18$ and $\eps>0$. For every sufficiently large
real $x$, every integer $1\le g\le x^{13\theta-5}$ and every three
residue classes $r_1,r_2,r_3$ modulo $g$, the interval
\[
                        (x,x+g^2x^{\theta+\eps}]
\]
contains at least $g x^{301\theta-117}$ distinct integers $m$ having a
factorization
\[
 m=a_1a_2a_3,\qquad 1\le a_i\le x^{\theta+\eps},\qquad
                  a_i\equiv r_i\pmod g\quad(1\le i\le3).
\]
The lower threshold depends only on $\theta$ and $\eps$.
\end{theorem}

At $\theta=\theta_0$ the two exponents $13\theta-5$ and $301\theta-117$
are $19/355$ and $3/355$, respectively. Taking $g=1$ gives \cref{main}.
To prescribe the first factor, I use an interval $g$ times as long
for the quadratic approximation. Its error then grows by $g^2$, which
costs a factor $g$ after taking a square root. A second factor $g$ comes
from rounding in a prescribed progression. None of the residues need be units.

\begin{corollary}\label{progressions}
Let $H=x^{\theta_0+\eps}$ with $\eps>0$ fixed. For sufficiently large $x$
and every integer $1\le g\le\min(x^{19/355},x^{\eps/4})$, each
residue class modulo $g$ contains at least $g x^{3/355}$ integers
$m\in(x,x+H]$ with $P^+(m)\le H$.
\end{corollary}
\begin{proof}
For the residue class $b$ prescribe $(b,1,1)$ in \cref{general}, using
$\theta=\theta_0$ and $\eps/2$ in place of $\eps$.
\end{proof}

\section{The choice of scales}\label{sec:scales}

I first explain the exponents with $g=1$. Given a positive integer $c$
and an integer $v>\sqrt{x/c}$, put $W=(v^2-x/c)^{1/2}$ and let $\ell$
be the largest integer strictly below $W$. The construction of
Erd\H{o}s and S\'ark\"ozy gives
\begin{equation}\label{diff}
 0<c(v-\ell)(v+\ell)-x=c(W-\ell)(W+\ell)\le 2cW .
\end{equation}
The strict inequality $\ell<W$ excludes the left endpoint even
when $W$ is an integer. Increasing $c$ makes $v$ smaller but increases
the spacing between the products in \eqref{diff}. The accuracy needed
in the first approximation is determined by the condition $cW\ll v$.

\subsection{The integral slope}

Following \citet[Lemma~2.1]{Korsky}, I seek a quadratic polynomial
$Az^2+bz+d$ with integer coefficients which lies just above
$Q\sqrt{x/z}$ on a full residue interval modulo $Q$. A root $c$ modulo
$Q$ in this interval gives an integer $v=(Ac^2+bc+d)/Q$.
For positive $A,Q$ set
\begin{equation}\label{phi}
 \phi(z)=Q\sqrt{x/z}-Az^2,\qquad
 t=\left(\frac{3Q\sqrt{x}}{8A}\right)^{2/5}.
\end{equation}
Then $\phi''(t)=0$ and
\begin{equation}\label{slope}
 \phi'(t)=-\frac{10}{3}At
         =-\frac{10}{3}\left(\frac38\right)^{2/5}A^{3/5}x^{1/5}Q^{2/5}.
\end{equation}
To the right of $t$ the slope decreases. If its fractional part at $t$
is at most $Z^{-\sigma}$, the distance to the next point with integral
slope is $O((t Z^{-\sigma}/A)^{1/2})$. This is where a small fractional
part pays for a longer residue interval.

Take $Q\asymp Z$, $A\asymp Z^\lambda$. At the point of integral slope
the curvature is $O((A Z^{-\sigma}/t)^{1/2})$. Balancing the resulting
tangent error $Z^2(AZ^{-\sigma}/t)^{1/2}$ with $Z^\lambda$ gives
$t\asymp Z^{4-\sigma-\lambda}$. Substitution in \eqref{phi} yields
\begin{equation}\label{scales}
 D=18-5\sigma-3\lambda,\qquad x=Z^D,\qquad
                \sqrt{x/t}\asymp Z^{7-2\sigma-\lambda}.
\end{equation}
An error $O(Z^\lambda)$ before division by $Q$ gives
$W\ll Z^{3-\sigma}$, so $cW$ and $v$ have the same upper bound when
$c\asymp t$. The estimates on the whole interval are proved in
\cref{sec:product}.

\subsection{Why fifth powers occur}

I take $Q=w(mn)^5$. For fixed $w$ the right side of \eqref{slope} is
then $\gamma_w(mn)^2$. Write $B=Z^\beta$ for the scale of $mn$.
The restriction $Q\asymp Z$ allows $\beta\le1/5$. I shall find fractional
parts in $(0,B^{-s})$ for each fixed $s<1/4$. Thus $\sigma=\beta s$
can approach $1/20$, and the exponent of $v$ in terms of $x$ approaches
\[
               \frac{7-2/20}{18-5/20}=\frac{138}{355}
                    \qquad(\lambda\to0).
\]
There are two difficulties. A rational coefficient with small denominator
can prevent a single hit in this open interval. I therefore allow a
finite choice of multipliers of $A$ before choosing $m,n$. Also, a
quadratic need not permute the classes modulo an odd prime dividing $Q$.
Here the freedom to vary $d$ over a short interval suffices.

Throughout, $\e(y)=\exp(2\pi i y)$, $\{y\}=y-\lfloor y\rfloor$ and
$\|y\|$ denotes distance to the nearest integer. The notation $B^{o(1)}$
in upper bounds permits a factor $O_\delta(B^\delta)$ for each fixed
$\delta>0$. All auxiliary exponents are fixed before $x$ tends to infinity.

\section{A finite choice of algebraic dilations}\label{sec:dilations}

A small denominator for each of several dilates would give simultaneous
approximations to algebraic multiples of a common real number. To eliminate
that number, I form products of the same degree in the numerators. Most
of the resulting coordinates can be tested by linear forms which vanish
on every term containing few approximation errors.

\begin{lemma}\label{escape}
Fix $C>0$ and $0<u<v$. There is a finite set $\mathcal P$ of odd primes, not containing $5$, with the following property. For every sufficiently large $B$ and every real $\xi$ with $1\le|\xi|\le B^C$, some $p\in\mathcal P$ admits a reduced fraction $b/q$ with
\[
 B^u\le q\le B^v,\qquad
             |\xi p^{3/5}-b/q|\le q^{-2}.
\]
\end{lemma}

\begin{proof}
I use the real form of Schmidt's Subspace Theorem \citep{Schmidt}: if $L_1,\ldots,L_D$ are linearly independent linear forms in $D\ge2$ variables with real algebraic coefficients and $\eta>0$, then the nonzero integer vectors $\mathbf z$ satisfying
\[
              \prod_{j=1}^D |L_j(\mathbf z)|<\|\mathbf z\|_\infty^{-\eta}
\]
lie in finitely many proper rational linear subspaces.

Choose $0<\delta<1$ such that
\[
 \kappa=v-u-\delta(C+u+v)>0.
\]
Let $d$ be a sufficiently large fixed integer, $n=2d$, and let $p_1,\ldots,p_n$ be distinct primes greater than $5$. Write $\alpha_i=p_i^{3/5}$ and $\alpha_I=\prod_{i\in I}\alpha_i$ for subsets of $[n]=\{1,\ldots,n\}$. The $\alpha_I$ are linearly independent over $\QQ$. To see this, start over $K=\QQ(\zeta_5)$ with a primitive fifth root of unity and adjoin all $p_i^{1/5}$. The Galois group embeds by its action on these roots into $(\Z/5\Z)^n$. A proper image would have a nonzero annihilating vector $(e_i)$ with entries in $\{0,\ldots,4\}$, so $\prod_i p_i^{e_i/5}\in K$. Taking the norm to $\QQ$ of its fifth power shows that $\prod_i p_i^{4e_i}$ is a rational fifth power, an impossibility. Thus the group is full. The monomials $\alpha_I$ transform by distinct characters; character orthogonality proves the independence.

Suppose, to the contrary, that along a sequence $B\to\infty$ there is, for each $B$, a real $\xi$ in the stated range for which all $n$ primes fail. By Dirichlet approximation with cutoff $\lfloor B^v\rfloor$, followed by reduction, there are integers $b_i,q_i$ with
\begin{equation}\label{badq}
 1\le q_i<B^u,\qquad b_i=\xi\alpha_i q_i+e_i,\qquad |e_i|\le 2 B^{-v}.
\end{equation}
Indeed Dirichlet's error for the fraction is at most $1/(q_i\lfloor B^v\rfloor)\le q_i^{-2}$, so a larger denominator would have sufficed.

Index the coordinates of an integer vector $\mathbf z$ by the $D=\binom{2d}{d}$ subsets $I$ of size $d$ and set
\[
       z_I=\prod_{i\in I} b_i\prod_{i\notin I}q_i.
\]
This vector is nonzero for large $B$, and $\|\mathbf z\|_\infty\ll B^{(C+2u)d}$. For a subset $J$ with $|J|\le d$, define the fixed algebraic vector
\[
 (\mathbf v_J)_I=
 \begin{cases}\alpha_{I\setminus J},& J\subseteq I,\\
                 0,&\text{otherwise}.\end{cases}
\]
There is an exact expansion
\begin{equation}\label{tensor}
 \mathbf z=\sum_{|J|\le d}\xi^{d-|J|}
       \left(\prod_{i\in J}e_i\right)
       \left(\prod_{i\notin J}q_i\right)\mathbf v_J .
\end{equation}
The factor $q_i$ is absent at each position where an error $e_i$ occurs. In particular a term with $|J|=d$ has only $d$ denominator factors.

The terms with $|J|<(1-\delta)d$ span a space of dimension at most
\[
 R=\sum_{j<(1-\delta)d}\binom{2d}{j}=o(D)\qquad(d\to\infty).
\]
Indeed $\binom{2d}{d-l}/D=\prod_{i=1}^l(d-i+1)/(d+i)\le
\exp(-l^2/(2d))$. For each other term the scalar coefficient in \eqref{tensor} is
\[
 \ll_d B^{C(d-|J|)+u(2d-|J|)-v|J|}\le B^{-\kappa d}.
\]
Choose $D-R$ independent real algebraic linear forms annihilating all the low-order vectors and extend to a basis of $D$ forms. They are fixed independently of $B,\xi$. Their product in absolute value at $\mathbf z$ is
\[
 \ll_d B^{-\kappa d(D-R)+(C+2u)dR}.
\]
Choose $d$ initially so large that the exponent is at most $-\kappa d D/2$. This gives the Subspace Theorem inequality for $\eta=\kappa/(4(C+2u))$ and all large $B$. Therefore a fixed nonzero rational linear form vanishes on an infinite subsequence of the vectors. But
\[
 \frac{z_I}{\xi^d\prod_{i=1}^{2d}q_i}
   =\prod_{i\in I}\left(\alpha_i+\frac{e_i}{\xi q_i}\right)
   \longrightarrow \alpha_I ,
\]
contradicting the independence just proved. This proves the lemma with $\mathcal P=\{p_1,\ldots,p_n\}$.
\end{proof}

Here $d$ is fixed in terms of $C,u,v$ before $B$ tends to infinity.
In particular the dimension in the Subspace Theorem does not vary with $B$.

\section{Quadratic phases on a product set}\label{sec:quad}

\begin{lemma}\label{quad}
Let $M=B^{1/4}$, $N=B^{3/4}$, and let $\mathcal M,\mathcal N$ be sets
of positive integers $m\asymp M$, $n\asymp N$ with
\[
            |\mathcal M|=M B^{o(1)},\qquad |\mathcal N|=N B^{o(1)}.
\]
Suppose there is a reduced fraction $a/q$ with
\begin{equation}\label{minor}
         B^{9/10}\le q\le B^{11/10},\qquad |\gamma-a/q|\le q^{-2}.
\end{equation}
For $0<s<1/4$ fixed and $\Delta=B^{-s}$, uniformly in $y\in\RR$,
\begin{equation}\label{hits}
 \#\{(m,n)\in\mathcal M\times\mathcal N:
                  0<\{\gamma(mn)^2-y\}<\Delta\}
       =(1+o(1))\Delta|\mathcal M||\mathcal N|.
\end{equation}
The error is uniform in $\gamma$ subject to \eqref{minor}.
\end{lemma}

\begin{proof}
Choose $s<\rho<1/4$, let $H=\lfloor B^\rho\rfloor$, and write
\[
 S(h)=\sum_{m\in\mathcal M}\sum_{n\in\mathcal N}
                \e(\gamma h m^2n^2).
\]
The estimate needed here is for the sum of $|S(h)|$, without a weight
$1/h$. I prove that, for arbitrary complex coefficients $|b_h|\le1$,
\begin{equation}\label{goal}
       \left|\sum_{h=1}^H b_h S(h)\right|
           \le |\mathcal M||\mathcal N| B^{(\rho-1/4)/2+o(1)} .
\end{equation}
Group the summands according to $d=hm^2$. With $L=\lceil C_1 HM^2\rceil$
for a sufficiently large constant $C_1$, the sum on the left is
$\sum_{d=1}^L c_d W_d$ before taking absolute values, where
\[
 c_d=\sum_{\substack{1\le h\le H,\ m\in\mathcal M\\hm^2=d}} b_h,
 \qquad W_d=\sum_{n\in\mathcal N}\e(\gamma d n^2).
\]
The number of possible $m$ for a fixed $d$ is at most the divisor
function of $d$. Hence
\begin{equation}\label{coeff}
      \sum_{d=1}^L |c_d|^2
       \le \max_{d\le L}|c_d|\sum_{d=1}^L|c_d|
       \le HM B^{o(1)}.
\end{equation}

I now include all the frequencies up to $L$ in the second moment.
Summation of the geometric progression in $d$ gives
\begin{align}
 \sum_{d=1}^L|W_d|^2
 &\le L|\mathcal N|+
   \sum_{\substack{n,n'\in\mathcal N\\n\ne n'}}
     \min\bigl(L,\|\gamma(n^2-n'^2)\|^{-1}\bigr) \notag\\
 &\ll LN+B^{o(1)}\sum_{1\le k\le C_2N^2}
                      \min(L,\|\gamma k\|^{-1}).\label{pairs}
\end{align}
When $\|\gamma k\|=0$, the minimum is interpreted as $L$. For $k>0$ the relation
$k=|n-n'|(n+n')$ gives at most twice the divisor count of $k$ choices
of $(n,n')$. In particular no distribution hypothesis on $\mathcal N$
in residue classes has been used.

For $K\ge1$ the approximation \eqref{minor} implies
\begin{equation}\label{spacing}
 \sum_{1\le k\le K}\min(L,\|\gamma k\|^{-1})
      \ll (K/q+1)\bigl(L+q\log(2q)\bigr).
\end{equation}
Indeed, for $k=k_0+j$, $1\le j\le q$, the points $\gamma k$ modulo one
are within $1/q$ of a translate of the $q$-grid, in some order.
Thus every arc of length $1/q$ contains $O(1)$ points from this block.
The arcs next to zero contribute $O(L)$, and the remaining arcs
contribute $O(q\log(2q))$. A partial block satisfies the same bound.

Here $L\asymp B^{\rho+1/2}=o(N)$ and $L\le q\le N^2$. Consequently
\eqref{pairs} and \eqref{spacing} give
\[
             \sum_{d=1}^L |W_d|^2\le N^2 B^{o(1)} .
\]
Cauchy--Schwarz and \eqref{coeff} yield
\[
 \frac{|\sum_{h=1}^H b_h S(h)|^2}{|\mathcal M|^2|\mathcal N|^2}
       \le \frac{H}{M} B^{o(1)} ,
\]
which proves \eqref{goal}.

For completeness, take $F\in C_c^\infty(\RR)$ real and form the
periodic function
\[
       F_{\Delta,y}(z)=\sum_{j\in\Z}F((z-y-j)/\Delta).
\]
Its $h$th Fourier coefficient is $\Delta\e(-hy)\widehat F(h\Delta)$,
where $\widehat F(t)=\int_\RR F(u)\e(-tu)\,du$.
Average $F_{\Delta,y}(\gamma(mn)^2)$ over $\mathcal M\times\mathcal N$.
The terms $0<|h|\le H$ contribute $o(\Delta)$ by \eqref{goal} and
$S(-h)=\overline{S(h)}$. For each fixed $J>1$ the remaining nonzero
frequencies contribute
\[
   \ll_{F,J}\Delta\sum_{h>H}(h\Delta)^{-J}
              \ll_{F,J}(H\Delta)^{1-J}=o(\Delta)
\]
upon choosing $J>1+s/(\rho-s)$. The average is therefore
$\Delta(\int_\RR F+o(1))$. Apply this first to a nonnegative smooth
function supported inside $(0,1)$ and bounded by one, and then to a
nonnegative smooth function at least one on $[0,1]$. Their integrals
can be made arbitrarily close to one from below and above. This proves
\eqref{hits}, including its assertion about endpoints.
\end{proof}

\begin{remark}\label{barrier}
The split into fourth and three-quarter powers follows from the two
terms in \eqref{pairs}. If $M=B^\mu$, $N=B^{1-\mu}$ and $L\asymp HM^2$,
the contributions of $N^2$ and $LN$ to the normalized squared bound are,
up to $B^{o(1)}$, respectively
\[
                    \frac{H}{M},\qquad \frac{H^2M}{N}.
\]
To save a power in both requires $\rho<\mu$ and $\rho+\mu<1/2$.
Thus this use of the full second moment cannot give $\rho>1/4$ even
if the rational approximation in \eqref{minor} is improved.
\end{remark}

\section{Quadratic congruences with a varying constant term}\label{sec:crt}

The prime factors of the modulus will all be smaller than the number of
available shifts of the constant term. Their product can be much larger.
I use differencing by multiples of one prime at a time, as in the
character sum method of \citet{GR}.

\begin{lemma}\label{crt}
Let $\lambda>0$ and let $r$ be a fixed positive integer with
$1/(5r)<\lambda$. Set $Y=Z^{1/(5r)}$ and $L=\lfloor Z^\lambda\rfloor$.
Suppose $Q$ has at most $5r$ distinct prime divisors, all in $[Y,2Y]$.
For integers $A,b,d,e$ with $(2Ae,Q)=1$, the number of integers $k$
in any interval of $L$ consecutive integers for which
\[
                  b^2-4A(d+ek)
\]
is a nonzero square modulo every prime divisor of $Q$ is
$(2^{-\omega(Q)}+o(1))L$, where $\omega(Q)$ counts distinct prime
divisors. For each such $k$ the congruence
\[
                     Az^2+bz+d+ek\equiv0\pmod Q
\]
is soluble. The error is uniform in the coefficients, the interval and $Q$.
\end{lemma}

\begin{proof}
First let $p_1,\ldots,p_a$ be distinct primes in $[Y,2Y]$,
$1\le a\le5r$. For each $i$, let $P_i$ over $\mathbb F_{p_i}$ be
a nonzero constant times a product of distinct linear factors, with
$1\le\deg P_i\le D_0$ for a fixed $D_0$. I claim that on every
integer interval $I$ of length at most $L$,
\begin{equation}\label{chars}
        \sum_{k\in I}\prod_{i=1}^a
                  \left(\frac{P_i(k)}{p_i}\right)=o(L)
\end{equation}
uniformly in these data. The symbols are Legendre symbols. For $a=1$
the complete character sum bound of \citet{Weil} gives
$O_{D_0}(\sqrt{p_1})$ per period since $P_1$ is squarefree and
nonconstant. A trivial estimate for a final partial period gives
$O_{D_0}(L/\sqrt Y+Y)=o(L)$.

Suppose the claim holds for $a-1$ and every fixed degree bound. Take
\[
          T=\left\lfloor\min(\sqrt Y,\sqrt{L/Y})\right\rfloor .
\]
Then $T\to\infty$ and $TY=o(L)$. Average the sum over translations by
$h p_a$, $1\le h\le T$, at cost $O(TY)$. The last character is unchanged.
Writing $F$ for the product of the first $a-1$ characters, I obtain by
Cauchy--Schwarz the following upper bound for the square of the absolute
value of the translated average:
\[
 \frac{L}{T^2}\sum_{h,k=1}^T
       \left|\sum_{j\in I} F(j+h p_a) F(j+k p_a)\right|.
\]
For each $i<a$, a common root of $P_i(z+h p_a)$ and $P_i(z+k p_a)$
forces $(h-k)p_a$ to be a difference of two roots of $P_i$ modulo $p_i$.
Since $p_a$ is a unit modulo $p_i$ and $T<Y$, altogether
$O_{a,D_0}(T)$ pairs are exceptional. Their contribution is $O_{a,D_0}(L^2/T)$.
For every other pair the product polynomials are squarefree of degrees at
most $2D_0$. The induction hypothesis gives $o(L^2)$ in total, proving
\eqref{chars}.

Now put $D(k)=b^2-4A(d+ek)$. Its linear coefficient is invertible
modulo every $p\mid Q$. Expanding and using \eqref{chars} gives, for
$|I|=L$,
\[
 \sum_{k\in I}\prod_{p\mid Q}\left(1+\left(\frac{D(k)}p\right)\right)
                   =L+o(L).
\]
Indices with some zero symbol contribute $O_r(L/Y+1)=o(L)$. At all
other indices the product is $2^{\omega(Q)}$ or zero, giving the count.
A nonzero square discriminant gives a simple root modulo $p$, since
the square of the derivative at the root equals the discriminant modulo
$p$. A root modulo $p^i$ lifts to one modulo $p^{i+1}$ by adding
a suitable multiple of $p^i$, determined by a linear congruence modulo
$p$. The Chinese remainder theorem now gives a root modulo $Q$.
\end{proof}

\section{Selecting the moduli}\label{sec:moduli}

Fix a rational number $0<\beta\le1/5$ and real numbers $0<s<1/4$ and
$0<\lambda<1/10$. Put
\begin{equation}\label{param}
 \sigma=\beta s,\quad D=18-5\sigma-3\lambda,\quad
 Z=x^{1/D},\quad B=Z^\beta,\quad A_0=2^{\lceil\log_2 Z^\lambda\rceil}.
\end{equation}
Let $g$ be a positive integer satisfying
\begin{equation}\label{g}
                          g\le Z^{1-\sigma-\lambda}.
\end{equation}
All estimates below are uniform in $g$. The choice of $\beta,s,\lambda$
in terms of $\theta,\eps$ will be made at the end of the proof.

\begin{proposition}\label{moduli}
For all sufficiently large $x$ there are an integer $A\asymp Z^\lambda$
and at least
\[
                        Z^{1-4\beta-\sigma-o(1)}
\]
distinct integers $Q\asymp Z$ coprime to $2Ag$ such that
\begin{equation}\label{found}
             0<\{\phi'(t)\}< Z^{-\sigma}
\end{equation}
with $\phi,t$ as in \eqref{phi}. All the $Q$ satisfy the hypotheses on
the prime factors in \cref{crt} for a common fixed $r$.
\end{proposition}

\begin{proof}
Choose an integer $r$ with $1/(5r)<\lambda$ such that the three numbers
\[
      d_1=5r\beta/4,\qquad d_2=15r\beta/4,\qquad d_3=5r(1-5\beta)
\]
are integers. Such a choice is possible by rationality of $\beta$.
Partition $[Y,2Y]$, $Y=Z^{1/(5r)}$, into $d_1+d_2+d_3=5r(1-4\beta)$
equal subintervals, assigning each endpoint only once. Discard primes
dividing $g$. This removes $O_r(1)$ primes since $g\le Z$ and $Y^{5r}=Z$.

Form $m,n,w$ by multiplying one prime from each of the first $d_1$,
next $d_2$ and last $d_3$ subintervals, respectively. If $d_3=0$, take
$w=1$. Denote the sets of choices by $\mathcal M,\mathcal N,\mathcal W$.
By the prime number theorem each subinterval still contains
$\gg_r Y/\log Y$ primes. Unique factorization gives
\begin{align*}
 m&\asymp B^{1/4}, &|\mathcal M|&=B^{1/4+o(1)},\\
 n&\asymp B^{3/4}, &|\mathcal N|&=B^{3/4+o(1)},\\
 w&\asymp Z^{1-5\beta}, &|\mathcal W|&=Z^{1-5\beta+o(1)} .
\end{align*}
The map $(m,n,w)\mapsto Q=w(mn)^5$ is injective, since the prime
ranges identify the three groups. Every such $Q$ has size $\asymp Z$
and at most $5r$ distinct prime factors.

For $w\in\mathcal W$ define
\[
 \xi_w=-\frac{10}{3}\left(\frac38\right)^{2/5}A_0^{3/5}x^{1/5}w^{2/5}.
\]
Using \eqref{param} gives
\[
 |\xi_w|\asymp Z^{(3\lambda+D+2-10\beta)/5}
             =Z^{4-\sigma-2\beta}.
\]
In particular $1\le|\xi_w|\le B^{4/\beta}$ for sufficiently large $Z$.
Apply \cref{escape} with $C=4/\beta$, $u=9/10$, $v=11/10$.
The prime it supplies may depend on $w$. Since the set of primes is
fixed, one prime $p$ works for $\gg|\mathcal W|$ choices of $w$.
Retain only those choices and set
\[
                  A=p A_0,\qquad \gamma_w=p^{3/5}\xi_w.
\]
For large $Z$ all primes in that finite set are less than $Y$, and
$A_0$ is a power of two. Thus $(Q,2Ag)=1$.

For each retained $w$, the coefficient $\gamma_w$ satisfies
\eqref{minor}, possibly with a different fraction for each $w$.
By \eqref{slope}, $\phi'(t)=\gamma_w(mn)^2$. Apply \cref{quad}
with $y=0$ and $B^{-s}=Z^{-\sigma}$. This gives
$\gg B^{-s}|\mathcal M||\mathcal N|$ pairs satisfying \eqref{found}
for each such $w$. Their total number is at least
\[
       Z^{1-5\beta+\beta(1-s)-o(1)}=Z^{1-4\beta-\sigma-o(1)}.
\]
Injectivity gives the asserted count of moduli, all with the same $A$.
\end{proof}

\section{From a modulus to distinct products}\label{sec:product}

Fix $A$ and the family of moduli in \cref{moduli}. In this section
write $V=Z^{7-2\sigma-\lambda}$ and $L=\lfloor Z^\lambda\rfloor$.

\subsection{Approximation on an interval of length \texorpdfstring{$gQ$}{gQ}}

Fix one of the moduli $Q$. By \eqref{phi} and \eqref{param},
$t\asymp Z^{4-\sigma-\lambda}$. Differentiation gives
\[
       -\phi''(t+y)=2A\bigl(1-(1+y/t)^{-5/2}\bigr)
                         \asymp Ay/t\qquad (0<y\le t).
\]
Consequently $\phi'(t)-\phi'(t+y)\asymp Ay^2/t$ in this range. Put
$b=\lfloor\phi'(t)\rfloor$. By \eqref{found} and the fact that the drop
at $y=t$ is $\asymp At$, there is a unique $u>t$ with
\begin{equation}\label{u}
 \phi'(u)=b,\qquad
       u-t\ll(t Z^{-\sigma}/A)^{1/2}\ll Z^{2-\sigma-\lambda}.
\end{equation}
By \eqref{g} one also has $gQ\ll Z^{2-\sigma-\lambda}$. Thus throughout
$[u,u+gQ]$,
\[
           |\phi''(z)|\ll A(u-t+gQ)/t\ll Z^{\lambda-2}.
\]
The tangent lies above the graph by concavity. Rounding its intercept
up to $d_0=\lceil\phi(u)-bu\rceil$ gives
\begin{equation}\label{tangent}
       0\le bz+d_0-\phi(z)\ll 1+(gQ)^2 Z^{\lambda-2}
                                \ll g^2 Z^\lambda
                    \qquad(u\le z\le u+gQ).
\end{equation}

\subsection{The prescribed residues}

Choose integer representatives of the three prescribed residues.
Two have the same parity. Denote these by $r_-,r_+$ and the remaining
representative by $c_*$. This ordering is fixed for the rest of the
construction. Put
\[
             v_*=(r_-+r_+)/2,\qquad \ell_*=(r_+-r_-)/2 .
\]
These are integers even when $g$ is even; no division in $\Z/g\Z$ is
involved. I impose $c\equiv c_*$, $v\equiv v_*$ and $\ell\equiv\ell_*$
modulo $g$, and restore the original ordering of $c,v-\ell,v+\ell$
at the end.

Consider the shifts
\begin{equation}\label{shifts}
 \begin{split}
       &g^2 L\le j<2g^2 L,\\
       &j\equiv Q v_*-A c_*^2-b c_*-d_0\pmod g .
 \end{split}
\end{equation}
There are exactly $gL$ such integers. Writing them as $j=j_*+gk$
with a fixed representative $j_*$, split the $k$'s into $g$ blocks
of $L$ consecutive integers. Apply \cref{crt} to each block with
$d=d_0+j_*$ and $e=g$; this is permissible since $(2Ag,Q)=1$.
By uniformity of that lemma and $\omega(Q)\le5r$, at least
$\gg_r gL$ choices of $j$ give a solution to
\begin{equation}\label{root}
                    Ac^2+bc+d_0+j\equiv0\pmod Q .
\end{equation}
For each such $j$ choose one root class. Combine it with
$c\equiv c_*\pmod g$ by the Chinese remainder theorem and take the
unique representative in $[u,u+gQ)$. Then
\begin{equation}\label{v}
      v=\frac{Ac^2+bc+d_0+j}{Q}\in\Z,\qquad v\equiv v_*\pmod g .
\end{equation}
Indeed, \eqref{shifts} gives the congruence after multiplication by $Q$,
and $Q$ is invertible modulo $g$.

\subsection{Rounding the difference of the two larger factors}

The positive lower bound on $j$ in \eqref{shifts} ensures that the
following estimate is two-sided:
\begin{equation}\label{above}
 v-\sqrt{x/c}=\frac{bc+d_0-\phi(c)+j}{Q}\asymp g^2 Z^{\lambda-1},
\end{equation}
by \eqref{tangent}. Here $c\asymp Z^{4-\sigma-\lambda}$ and
$\sqrt{x/c}\asymp V$. By \eqref{g} the right side of \eqref{above} is
$O(Z^{1-2\sigma-\lambda})=o(V)$, so $v\asymp V$. It follows that
\[
 W=\sqrt{v^2-x/c}
    =\bigl((v-\sqrt{x/c})(v+\sqrt{x/c})\bigr)^{1/2}
    \asymp g Z^{3-\sigma}.
\]
Let $\ell$ be the largest integer strictly below $W$ congruent to
$\ell_*$ modulo $g$. Then $0<W-\ell\le g$. Since $W/g\to\infty$ and
$W<v$, both $v-\ell$ and $v+\ell$ are positive and $\ll V$, as is $c$.
The product $m=c(v-\ell)(v+\ell)$ has the prescribed factor residues
and satisfies
\begin{equation}\label{gap}
       0<m-x=c(W-\ell)(W+\ell)\le2gcW\ll g^2 V .
\end{equation}

\subsection{Counting integers rather than representations}

For fixed $x,A$ the function $t=t(Q)$ in \eqref{phi} satisfies
\[
             t'(Q)=\frac{2t(Q)}{5Q}\asymp Z^{3-\sigma-\lambda}
\]
throughout the range of moduli. By \eqref{u} and \eqref{g}, every
chosen $c$ satisfies
\[
                     0\le c-t(Q)\ll Z^{2-\sigma-\lambda}.
\]
Hence the sets of possible $c$ for distinct integer moduli are disjoint
for large $Z$. This is the reason for retaining just one prime $p$
in \cref{moduli}.

The ordered triple $(c,v-\ell,v+\ell)$ determines $Q$ by its first
entry and $v$ by its other two entries. It therefore determines $j$ by
\eqref{v}, since $b$ and $d_0$ are fixed once $Q$ is given. Thus each
successful pair $(Q,j)$ contributes a different ordered triple.
By \eqref{gap} and \eqref{g}, $m=x+o(x)$, since
$g^2V\le Z^{9-4\sigma-3\lambda}=o(Z^D)$. A positive integer of this size
has at most $\tau_2(m)^2=Z^{o(1)}$ ordered factorizations into three
positive integers, where $\tau_2$ is the usual divisor function.
Using \cref{moduli} and the $\gg_r gL$ shifts per modulus, I obtain
at least
\begin{equation}\label{count}
                g Z^{1-4\beta-\sigma+\lambda-o(1)}
\end{equation}
distinct integers with the required residues, with gap $O(g^2 V)$ and
all three factors $O(V)$.

\section{The exponents}\label{sec:exponents}

\begin{proof}[Proof of \cref{general}]
By \eqref{g}, \eqref{gap} and \eqref{count}, the exponents of interest
in terms of $x$ are
\[
 \tau=\frac{7-2\sigma-\lambda}{D},\qquad
 \nu=\frac{1-4\beta-\sigma+\lambda}{D},\qquad
 \eta=\frac{1-\sigma-\lambda}{D}.
\]
The interval has length $O(g^2 x^\tau)$, the factor bound is $O(x^\tau)$
and the count is at least $g x^{\nu-o(1)}$ whenever $g\le x^\eta$.
Put
\[
 \sigma_0=\frac{7-18\theta}{2-5\theta}\in(0,1/20],\qquad
 \beta_0=4\sigma_0\le1/5.
\]
At the limiting parameters $(\beta,s,\lambda)=(\beta_0,1/4,0)$ one has
\begin{align*}
 \frac{7-2\sigma_0}{18-5\sigma_0}&=\theta,\\
 \frac{1-17\sigma_0}{18-5\sigma_0}&=301\theta-117,\\
 \frac{1-\sigma_0}{18-5\sigma_0}&=13\theta-5 .
\end{align*}
To absorb the divisor bound in \eqref{count} without losing a power
of $x$ in the stated lower bound, I approach the last two limits
from above. First take rational $\beta\le\beta_0$ close to $\beta_0$ and $s<1/4$
close to $1/4$. Then $\sigma=\beta s<\sigma_0$. With $\lambda=0$,
\[
 \nu\ge\frac{1-4\beta_0-\sigma}{18-5\sigma}>301\theta-117,
 \qquad
 \eta=\frac{1-\sigma}{18-5\sigma}>13\theta-5 ,
\]
since both fractions decrease strictly with $\sigma$.
The choices can be made so that also $\tau<\theta+\eps/2$.
Now fix $\lambda>0$ small enough to preserve all three strict inequalities
and to satisfy $\lambda<1/10$. Taking $x$ sufficiently large absorbs
the constants in the interval and factor bounds, and the strict margin
in $\nu$ absorbs the divisor loss in \eqref{count}. This proves
\cref{general}.
\end{proof}

\subsection{An explicit choice at the left endpoint}

For \cref{main} the modulus can be a fifth power with no additional
squarefree factor. To check all three margins directly, let
$0<\delta<\min(1/20,\eps)$ and put
\[
 \beta=\frac15,\qquad s=\frac14-5\delta,\qquad
 \sigma=\frac1{20}-\delta,\qquad \lambda=\frac\delta2 .
\]
Then $D=71/4+7\delta/2$, and the exact differences are
\[
 \tau-\frac{138}{355}=\frac{99\delta}{710D},\qquad
 \nu-\frac{3}{355}=\frac{1044\delta}{710D},\qquad
 \eta-\frac{19}{355}=\frac{222\delta}{710D}.
\]
Thus $\tau<138/355+\eps/2$ while both remaining exponents have a
strict surplus. For example, $\delta=1/20000$ gives
$\tau<0.388733$ and hence $k(N)+f(N)\ll N^{0.388733}$.

The count exponent $3/355$ comes from the $Z^{1/5+o(1)}$ available
fifth powers and a slope window of limiting width $Z^{-1/20}$. By \cref{barrier}, changing the relative sizes of $m,n$ alone
does not improve this width. This restriction belongs to the second
moment estimate, not to the conjecture on $k(N)$.

\phantomsection
\addcontentsline{toc}{section}{References}


\end{document}